\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amssymb,amsmath,mathtools}
\usepackage{enumitem}
\usepackage[margin=2.7cm]{geometry}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{maintheorem}{Theorem}

\newtheorem*{theorem*}{Theorem}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Spec}{\mathrm{Spec}}
\newcommand{\Hom}{\mathrm{Hom}}
\newcommand{\ad}{\mathrm{ad}}
\newcommand{\Frob}{\mathrm{Frob}}
\newcommand{\Ord}{\mathrm{Ord}}
\newcommand{\Art}{\mathrm{Art}}
\newcommand{\Ind}{\mathrm{Ind}}
\newcommand{\rhobar}{\bar\rho}
\newcommand{\So}{\Sigma_{\mathrm o}}
\newcommand{\Sn}{\Sigma_{\mathrm n}}
\newcommand{\cl}{\mathrm{cl}}
\newcommand{\ps}{\mathrm{ps}}
\newcommand{\ord}{\mathrm{ord}}
\newcommand{\HT}{\mathrm{HT}}
\newcommand{\Nm}{\mathrm N}

\newcommand{\St}{\mathrm{St}}

\title[Fully ordinary subfamilies in the mixed case]{Fully ordinary subfamilies and the Fontaine--Mazur conjecture in the residually reducible mixed case}
\author{Luis V. Dieulefait}
\address{Departament de Matem\`atiques i Inform\`atica,
  Universitat de \break Barcelona, Gran Via de les Corts Catalanes,
  585. 08007 Barcelona}
\email{ldieulefait@ub.edu}

\begin{document}

\begin{abstract}
Let $F$ be a totally real field, abelian over $\Q$, in which an odd prime $p$ splits completely, and let $\rho:G_F\to\GL_2(\overline\Q_p)$ be a continuous, absolutely irreducible, totally odd representation, unramified outside finitely many places and de Rham with distinct Hodge--Tate weights at the places above $p$, with reducible residual representation. We prove that $\rho$ is modular in the mixed case, in which $\rho$ is reducible at some places above $p$ and irreducible at the others, provided that the ratio of the two residual characters extends to $G_\Q$ and its restriction to $G_{\Q_p}$ is not $\omega^{\pm1}$. The case where this restriction is trivial is allowed. No assumption is made on the splitness of $\rho$ at the reducible places, on potential modularity, or on the local behaviour of $\rho$ away from $p$. A suitable irreducible component through the point of $\rho$ in a partially ordinary deformation space contains a fully ordinary subfamily of maximal dimension; when the restriction of the residual ratio to $G_{\Q_p}$ is trivial, this subfamily lives on a cover of the deformation space which records the ordinary characters, following Pan. A classical point of this subfamily is a regular point of the deformation space, by the vanishing of adjoint Selmer groups, and a dimension estimate for a partially ordinary Hecke algebra then identifies the component of $\rho$ with a component of the Hecke algebra.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Setting}
Let $p$ be an odd prime and $F$ a totally real field, abelian over $\Q$, in which $p$ splits completely, so that $F_v=\Q_p$ for every place $v\mid p$. Let $E/\Q_p$ be a finite extension with ring of integers $\cO$, uniformizer $\varpi$ and residue field $\F$, which we enlarge when necessary. Let $\rho:G_F\to\GL_2(E)$ be a continuous, absolutely irreducible, totally odd representation, unramified outside finitely many places. Let $\Sigma_p$ be the set of places above $p$, fix a partition $\Sigma_p=\Sn\sqcup\So$, and consider, as in \cite[§1.2]{Die26}, the conditions:
\begin{itemize}
\item[(N)] for $v\in\Sn$, $\rho_v=\rho|_{G_{F_v}}$ is irreducible and de Rham with distinct Hodge--Tate weights;
\item[(O)] for $v\in\So$, $\rho_v$ is reducible and de Rham with distinct Hodge--Tate weights;
\item[(R)] $\rhobar^{ss}=\bar\chi_1\oplus\bar\chi_2$, and the character $\bar\chi=\bar\chi_1\bar\chi_2^{-1}$ extends to a character of $G_\Q$.
\end{itemize}
After enlarging $E$, irreducibility of a local representation always means absolute irreducibility. Under (O), the Jordan--Hölder character of $\rho_v$ with the smaller Hodge--Tate number is a subcharacter of $\rho_v$ \cite[Lemma~2.1]{Die26}. It is the \emph{classical character} $\psi^{\cl}_v$, the one which occurs for ordinary modular forms. Since $\bar\chi$ comes from $G_\Q$ and $p$ splits completely, $\bar\chi|_{G_{F_v}}$ is the same character of $G_{\Q_p}$ for all $v\mid p$. In particular, either $\bar\chi|_{G_{F_v}}\neq1$ for every $v\mid p$, or $\bar\chi|_{G_{F_v}}=1$ for every $v\mid p$. Note that our condition (R) is weaker than the condition (R) of \cite[§1.2]{Die26}, which also requires $\bar\chi|_{G_{F_v}}\neq1$ for every $v\mid p$.

The case $\So=\emptyset$ is due to Pan \cite{Pan22} and Zhang \cite{Zha25}, and the case $\Sn=\emptyset$ to Pan \cite[Theorems~5.1.2 and~6.1.2]{Pan22}. In the mixed case, in which both are non-empty, the following result is proved in \cite{Die26}.

\begin{theorem*}[{\cite[Theorem~A]{Die26}}]
Assume \textup{(N)}, \textup{(O)} and \textup{(R)}, that $\bar\chi|_{G_{F_v}}\neq1$ for $v\mid p$, and that $\rho_v$ is non-split for every $v\in\So$. Then $\rho$ is modular.
\end{theorem*}

\subsection{Main result}

\begin{maintheorem}\label{thm:main}
Assume \textup{(N)}, \textup{(O)}, \textup{(R)}, and
\begin{itemize}
\item[(a)] $\bar\chi|_{G_{F_v}}\neq\omega^{\pm1}$ for one, equivalently every, place $v\mid p$.
\end{itemize}
Then $\rho$ is modular.
\end{maintheorem}

No assumption is made on the splitness of $\rho_v$ for $v\in\So$, on the Hodge--Tate weights beyond (N) and (O), on the degree of $F$, or on the restrictions of $\rho$ to the decomposition groups away from $p$. Condition (a) is a single condition on the restriction to $G_{\Q_p}$ of the extension of $\bar\chi$ to $G_\Q$. It says that $\rhobar^{ss}|_{G_{\Q_p}}$ is not a twist of $1\oplus\omega$, the case excluded by Kisin \cite{Kis09a} and later treated by Hu--Tan \cite{HT15} and Tung \cite{Tun21}. It holds automatically when $\bar\chi|_{G_{F_v}}=1$, since $p$ is odd. Theorem~\ref{thm:main} thus covers two cases, which correspond to the cases~1 and~2 of Pan's proof in the irreducible case \cite[§§7.2--7.3]{Pan22}:
\begin{itemize}
\item the \emph{generic case}, $\bar\chi|_{G_{F_v}}\neq1,\omega^{\pm1}$;
\item the \emph{trivial case}, $\bar\chi|_{G_{F_v}}=1$.
\end{itemize}
In the generic case, the essential use of (a) is to make the reducibility ideal at the places of $\Sn$ principal (Lemma~\ref{lem:red}(1)); it also simplifies the local smoothness and global dimension estimates of Proposition~\ref{prop:GW}. In the trivial case, the two characters of a reducible local representation are not distinguished residually, and we follow Pan's character cover \cite[§7.3]{Pan22}: the ordinary characters are recorded as additional data, and the reducible locus at a place of $\Sn$ is the image of a graph map whose kernel is generated by three elements, in a ring with two more variables (Lemma~\ref{lem:red}(2)). See Remark~\ref{rem:b}.

\subsection{The method}
Let $R^{\mathrm o}$ be the pseudo-deformation ring of $\rhobar^{ss}$ which is ordinary at the places of $\So$, with the reduction of the classical character prescribed as subcharacter, and unrestricted at the places of $\Sn$; the ordinary characters at the places of $\So$ are part of the data (in the generic case they are determined by the pseudo-representation). Let $x$ be the point defined by $\rho$. Let $\T^{\mathrm o}$ be the Hecke algebra of the part of the completed cohomology of a definite quaternion algebra which is ordinary at the places of $\So$ \cite[§3.3]{Die26}. It is a quotient of $R^{\mathrm o}$, and it carries the ordinary characters at $\So$ through its diamond operators. If $x$ lies in $\Spec\T^{\mathrm o}$, then the corresponding ordinary eigenvectors exist (Proposition~\ref{prop:dimT}), and the classicality criterion \cite[Theorem~4.2]{Die26} shows that $\rho$ is modular. The proof that it does has four steps. Write $d=[F:\Q]$.
\begin{enumerate}
\item A Greenberg--Wiles estimate gives an irreducible component $C$ of $\Spec R^{\mathrm o}$ through $x$ of dimension at least $1+2d-|\So|$ (Proposition~\ref{prop:GW}).
\item In the generic case, the reducible locus at each place of $\Sn$ is cut out by one equation, by (a). In the trivial case, we pass to the cover which records a character $\psi_v$ at each place of $\Sn$; this adds two variables per place, and the condition that the pseudo-representation at $v$ be $\psi_v+\chi\psi_v^{-1}$ is given by three equations, so that the loss of dimension is again one per place. In both cases, cutting $C$ gives an irreducible family $D$ over $C$ which is reducible at every place above $p$, with ordinary subcharacters chosen uniformly on $D$, of dimension $1+d$. By Pan's finiteness theorem $D$ is finite and surjective over the Iwasawa algebra, so its classical points are dense. By Pan's theorem in the fully ordinary case and Hida theory, they lie in $\Spec\T^{\mathrm o}$ (Proposition~\ref{prop:hida}).
\item Let $y$ be a classical point of $D$ of sufficiently regular weight. By the Greenberg--Wiles formula, the tangent space of $R^{\mathrm o}$ at $y$ has the expected dimension $2d-|\So|$ as soon as the Bloch--Kato Selmer group $H^1_f(F,\ad^0\rho_y(1))$ vanishes, and this follows from the theorem of Newton and Thorne \cite[Theorem~5.4]{NT23} together with global duality. In the trivial case $y$ may be of CM type, but only by a CM extension not contained in $F(\mu_{p^\infty})$, which is allowed in loc.\ cit. Hence $R^{\mathrm o}$ is regular at $y$, $C$ is the only irreducible component of $\Spec R^{\mathrm o}$ through $y$, and $\dim C=1+2d-|\So|$ (Proposition~\ref{prop:smooth}). At the places away from $p$ where $\rho$ has Steinberg type, we use local--global compatibility at $y$ (Lemma~\ref{lem:St}).
\item Every irreducible component of $\Spec\T^{\mathrm o}$ has dimension at least $1+2d-|\So|$, by an adaptation of Pan's Gelfand--Kirillov dimension argument (Proposition~\ref{prop:dimT}). Hence an irreducible component of $\Spec\T^{\mathrm o}$ through $y$ is contained in $C$, and equal to it. Thus $x\in\Spec\T^{\mathrm o}$.
\end{enumerate}

The deep inputs are Pan's theorem in the fully ordinary case, the theorem of Newton--Thorne, local--global compatibility for Hilbert modular forms, and the theory of ordinary parts at the places of $\So$ together with the classicality criterion of \cite[§§3--4]{Die26}. Theorem~A of \cite{Die26} is not used. There are no nice primes, no connectedness arguments, no auxiliary primes, no local indecomposability theorems, and no Taylor--Wiles patching beyond the one contained in these results.

The pattern of steps (2)--(4) is that of Böckle \cite{Boc01}: one produces a modular point of $C$ at which the deformation ring is regular, and combines it with a lower bound for the dimension of the Hecke algebra. In the residually reducible case this was carried out by Deo \cite{Deo23} over $\Q$ and by Zhang \cite{Zha26}, over $\Q$ and, when $\So=\emptyset$, over abelian totally real fields in which $p$ splits completely. In particular, the cut of the unrestricted locus by the principal reducibility ideal, the use of Pan's ordinary finiteness theorem and the Newton--Thorne vanishing theorem already appear there. What is new here is the partially ordinary setting: the deformation ring $R^{\mathrm o}$ and the Hecke algebra $\T^{\mathrm o}$ with ordinary conditions at $\So$, the dimension estimate of Proposition~\ref{prop:dimT} for $\T^{\mathrm o}$, and the local analysis at the places of $\So$ and at the places of Steinberg type (Lemma~\ref{lem:St} and Proposition~\ref{prop:smooth}). In the trivial case, the character cover is that of Pan \cite[§7.3]{Pan22}, see also \cite[§4.2]{Zha26}; it is used there to produce pro-modular points, and here, in the partially ordinary setting, to produce a regular modular point.

\subsection*{Acknowledgments}
The author thanks Xinyao Zhang for suggesting that the character cover of Pan should allow the case $\bar\chi|_{G_{F_v}}=1$. The author acknowledges the use of Claude (Anthropic), an AI assistant, during the preparation of this work: it was used to check the relevant parts of the literature, to work out and verify technical details of the arguments and to help draft the manuscript.

\subsection*{Notation}
We use the conventions of \cite{Die26}: $\HT(\varepsilon)=-1$, characters of $G_{\Q_p}$ are identified with characters of $\Q_p^\times$ via the local Artin map normalized as in \cite{Pan22,Zha25}, and $\omega$ is the mod $p$ cyclotomic character. We write $G_v=G_{F_v}$, $I_v$ for its inertia subgroup, $\phi_v$ for a lift of the arithmetic Frobenius and $q_v=\Nm(v)$. For a pseudo-representation $T$ with coefficients in a ring $R$ and a prime $\mathfrak r$ of $R$, $\rho(\mathfrak r)$ is the semisimple representation over an algebraic closure of $k(\mathfrak r)$ with trace $T\bmod\mathfrak r$; for a point $z$ we also write $\rho_z$. A prime $\mathfrak r$ is \emph{irreducible} if $\rho(\mathfrak r)$ is absolutely irreducible. We write $h^i(V)=\dim H^i(V)$.

\section{Setup}\label{sec:setup}

\subsection{The base field}\label{subsec:field}
Twisting $\rho$ by the Teichmüller lift of $\bar\chi_2^{-1}$, we may assume $\rhobar^{ss}=1\oplus\bar\chi$. Put $\chi=\det\rho$, a totally odd de Rham character lifting $\bar\chi$. For every complex conjugation $c$ we have $\bar\chi(c)=-1\neq1$, since $p$ is odd. Thus the global characters $1$ and $\bar\chi$ are distinct, including in the case where their restrictions at $p$ coincide. We first normalize the determinant as in \cite[Remark~5.5.2]{Zha25}. Write $\chi=\alpha\varepsilon^k$ with $\alpha$ of finite order, and put $\chi_0=\widetilde{\bar\alpha}\varepsilon^k$, where $\bar\alpha=\bar\chi\omega^{-k}$ extends to $G_\Q$ by (R) and $\widetilde{\bar\alpha}$ is the Teichmüller lift. The character $\chi_0\chi^{-1}$ has finite $p$-power order, so it has a unique square root $\varphi$ of $p$-power order. Replacing $\rho$ by $\rho\otimes\varphi$, which has trivial reduction and Hodge--Tate weight $0$ and preserves (N), (O), (R), (a), local splitness and modularity, we may assume $\chi=\chi_0$. By \cite[Theorem~5.5.1, Remark~5.5.2]{Zha25} and the choice of the field made in their proof, there is a totally real extension $F_1/F$, abelian over $\Q$, of even degree, in which $p$ splits completely, such that $\rho|_{G_{F_1}}$ satisfies the conditions of \cite[§4.1]{Zha25} recalled in \ref{F2} below. (The hypothesis $\bar\chi|_{G_{F_v}}\neq1$ of \cite[Theorem~5.5.1]{Zha25} is only used there for the pro-modularity statement; the construction of $F_1$ in \cite[§5.5]{Zha25}, by Grunwald--Wang, does not use it. See also \cite[7.2.5]{Pan22}.) We replace $F$ by $F_1$ and $\rho$ by $\rho|_{G_{F_1}}$, which is absolutely irreducible by \cite[Lemma~4.4]{Die26}. The hypotheses of Theorem~\ref{thm:main} are preserved, since $F_{1,w}=F_v=\Q_p$ for $w\mid v\mid p$, and $\rho$ is modular if $\rho|_{G_{F_1}}$ is, by solvable descent \cite[Lemma~2.2.2]{BLGGT14}, \cite{AC89}. We keep the notation $\So$, $\Sn$ for the sets of places of $F_1$ above the original ones, write $d=[F:\Q]$, and let $\Sigma$ be the set of places above $p$ and those at which $\rho$ is ramified. Thus:
\begin{enumerate}[label=(F\arabic*)]
\item\label{F1} $F$ is totally real, abelian over $\Q$, of even degree $d\geq2$, and $p$ splits completely in $F$; $\rhobar^{ss}=1\oplus\bar\chi$;
\item\label{F2} for $v\in\Sigma\setminus\Sigma_p$: $p\mid q_v-1$, $\chi$ is unramified at $v$, $\chi(\phi_v)\equiv1\pmod\varpi$, and there is a character $\xi_v$ of $p$-power order of $k(v)^\times$ with $\mathrm{tr}\,\rho|_{I_v}=\xi_v+\xi_v^{-1}$ \cite[Remark~4.1.2]{Zha25}.
\end{enumerate}
Here $\Sigma$ is chosen after the twists and the base change. For the inertial assertion in \ref{F2}: the residual semisimplification at $v$ is trivial, so the residual image at $v$ is a $p$-group and $\rho(I_v)$ is pro-$p$, hence factors through tame inertia; by quasi-unipotence and since $\chi$ is unramified at $v$, its eigencharacters are $\xi_v,\xi_v^{-1}$ of $p$-power order, and Frobenius does not interchange them when $\xi_v\neq1$, since $q_v\equiv1\pmod p$ and $p>2$.
Since $p$ is odd, $\xi_v^2\neq1$ unless $\xi_v=1$. If $\xi_v\neq1$, then $\rho|_{G_v}\simeq\mu_1\oplus\mu_2$ with $\mu_1|_{I_v}=\xi_v$ and $\mu_2|_{I_v}=\xi_v^{-1}$, since these restrictions are distinct. If $\xi_v=1$, then $\rho|_{I_v}$ is unipotent and non-trivial, as $\rho$ is ramified at $v$. Hence $\rho|_{G_v}$ is of Steinberg type: its Weil--Deligne representation is $(\nu\oplus\nu|\cdot|,N)$ with $N\neq0$. Let $\Sigma_{\St}$ be the set of these places. For $v\in\Sigma_{\St}$ we fix $\sigma_v\in I_v$ mapping to a topological generator of the $p$-part of the tame inertia group.

\subsection{Deformation rings}\label{subsec:def}
Let $R^{\ps}$ be the universal deformation ring of the pseudo-representation $1+\bar\chi$ of $G_{F,\Sigma}$ with determinant $\chi$. For $v\in\So$ let $\bar\psi_v\in\{1,\bar\chi|_{G_v}\}$ be the reduction of $\psi^{\cl}_v$, and for $v\in\Sn$ put $\bar\psi_v=1$. For $v\mid p$ let $\Lambda_v$ be the universal deformation ring of the character $\bar\psi_v$ of $G_v$; since $p$ is odd, the maximal pro-$p$ abelian quotient of $G_{\Q_p}$ is isomorphic to $\Z_p^2$, so $\Lambda_v\simeq\cO[[x_1,x_2]]$. Let $\Xi$ be the finite set of tuples $\xi'=(\xi'_v)_{v\in\Sigma\setminus\Sigma_p}$ with $\xi'_v\in\{\xi_v,\xi_v^{-1}\}$.

\begin{definition}\label{def:rings}
\begin{enumerate}
\item Let $R^{\mathrm o}$ be the ring which pro-represents the functor of tuples $(T;(\psi_v)_{v\in\So})$, where $T$ is a pseudo-representation of $G_{F,\Sigma}$ lifting $1+\bar\chi$ with determinant $\chi$, and $\psi_v:G_v\to R^\times$ is a character lifting $\bar\psi_v$, such that:
\begin{itemize}
\item $T|_{I_v}=\xi_v+\xi_v^{-1}$ for $v\in\Sigma\setminus\Sigma_p$;
\item for $v\in\So$, $T|_{G_v}=\psi_v+\chi\psi_v^{-1}$, and $T$ is $\psi_v$-ordinary in the sense of \cite[Definition~5.3.2]{Pan22} (recalled in \cite[§2.2]{Die26}).
\end{itemize}
\item Let $R^{\ps,\ord}$ be the ring which pro-represents the functor of tuples $(T;(\psi_v)_{v\mid p})$ such that $(T;(\psi_v)_{v\in\So})$ is as in (1) and, for $v\in\Sn$, $\psi_v:G_v\to R^\times$ lifts $1$ and $T|_{G_v}=\psi_v+\chi\psi_v^{-1}$.
\end{enumerate}
\end{definition}

These rings are quotients of $R^{\ps}\widehat\otimes_\cO\widehat\bigotimes_v\Lambda_v$ by closed conditions. For $v\mid p$, the map $R^{\ps}_v\to\Lambda_v$ given by $\psi\mapsto\psi+\chi\psi^{-1}$, where $R^{\ps}_v$ is the deformation ring of $(1+\bar\chi)|_{G_v}$ with determinant $\chi|_{G_v}$, is finite: $\Lambda_v$ is topologically generated by the values of the universal character on two topological generators of the pro-$p$ abelianization, and these values are roots of the polynomials $X^2-T(\sigma)X+\chi(\sigma)$ \cite[7.3]{Pan22}. Hence $R^{\mathrm o}$ and $R^{\ps,\ord}$ are finite over $R^{\ps}$.
\begin{itemize}
\item In the generic case, $\bar\chi|_{G_v}\neq1$, so a decomposition $T|_{G_v}=\psi+\chi\psi^{-1}$ with $\psi$ lifting a given $\bar\psi_v\in\{1,\bar\chi|_{G_v}\}$ is unique. Hence $\psi_v$ is determined by $T$, and $R^{\mathrm o}$ and $R^{\ps,\ord}$ are quotients of $R^{\ps}$: $R^{\mathrm o}$ is the quotient by the tame conditions, by reducibility at the places of $\So$ and by the ordinarity conditions, and $R^{\ps,\ord}$ is its quotient by the condition that $T|_{G_v}$ is reducible for every $v\in\Sn$.
\item In the trivial case, $\bar\chi|_{G_v}=1$ and $\bar\psi_v=1$ for every $v\mid p$, and both $\psi_v$ and $\chi\psi_v^{-1}$ lift $1$. The character $\psi_v$ is then an additional datum, as in Pan's ring $R^{\ps,\ord}_1$ \cite[6.1.1]{Pan22}, and the map $\Spec R^{\mathrm o}\to\Spec R^{\ps}$ is finite but not, in general, a closed immersion. At the places $v\in\Sn$, the involution $\psi_v\mapsto\chi\psi_v^{-1}$ is an automorphism of $R^{\ps,\ord}$ over $R^{\mathrm o}$.
\end{itemize}

The point $x$ defined by $\mathrm{tr}\rho$ and the characters $\psi^{\cl}_v$, $v\in\So$, lies in $\Spec R^{\mathrm o}[1/p]$: $\psi^{\cl}_v$ lifts $\bar\psi_v$ by definition, $\rho_v$ has a stable line on which $G_v$ acts by $\psi^{\cl}_v$, and hence $\mathrm{tr}\rho$ is $\psi^{\cl}_v$-ordinary \cite[Lemma~2.3(1)]{Die26}. Thus $\psi_v(x)=\psi^{\cl}_v$ for $v\in\So$. (In the generic case this is automatic: the two Jordan--Hölder characters of $\rho_v$ have distinct reductions, and $\psi^{\cl}_v$ is the one lifting $\bar\psi_v$.)

Let $\Lambda=\cO[[\prod_{v\mid p}(1+p\Z_p)]]$, a power series ring over $\cO$ in $d$ variables.

\begin{lemma}\label{lem:finite}
Let $D$ be an irreducible closed subset of $\Spec R^{\ps,\ord}$, and assume that for every $v\in\Sn$ there is $\psi_{v,\mathrm s}\in\{\psi_v,\chi\psi_v^{-1}\}$ such that $T$ is $\psi_{v,\mathrm s}$-ordinary on $D$; put $\psi_{v,\mathrm s}=\psi_v$ for $v\in\So$. Then $D$ is finite over $\Lambda$, through the restrictions of the characters $\psi_{v,\mathrm s}$ to $\Art(1+p\Z_p)\subset I_v$. In particular $\dim D\leq1+d$, and if $\dim D=1+d$ then $D$ is finite over, and surjective onto, $\Spec\Lambda$.
\end{lemma}

\begin{proof}
In the generic case, $R^{\ps,\ord}$ is a quotient of the ring of \cite[5.1.1]{Pan22}, whose defining local condition is reducibility of the pseudo-representation, without prescribing a stable character. By \cite[Theorem~5.1.2(1)]{Pan22}, this ring is finite over the Iwasawa algebra defined using the local characters lifting $1$ (see also \cite[Theorem~4.2.3]{Zha25}). Since $F_v=\Q_p$, Pan's pro-$p$ completion of $\cO_{F_v}^\times$ is $1+p\Z_p$, and that Iwasawa algebra is our $\Lambda$. Its map to $\cO(D)$ may be replaced by the map defined by $\psi_{v,\mathrm s}$: at a place where this character lifts $\bar\chi|_{G_v}$ the change is the continuous automorphism
\[
[u]\longmapsto\chi(\Art(u))[u]^{-1}\qquad(u\in1+p\Z_p)
\]
of the corresponding factor of $\Lambda$. It has the same image and preserves finiteness, exactly as in \cite[5.7.12]{Pan22}. This changes the weight coordinates, without changing any prescribed ordinary line. The hypotheses of the finiteness theorem hold by \ref{F1}, (R), $\bar\chi|_{G_v}\neq1$ and the oddness and de Rham property of $\chi$.

In the trivial case, applying the involution $\psi_v\mapsto\chi\psi_v^{-1}$ at the places $v\in\Sn$ where $\psi_{v,\mathrm s}=\chi\psi_v^{-1}$ maps $D$ isomorphically onto an irreducible closed subset $D'$ on which $T$ is $\psi_v$-ordinary for every $v\mid p$. Hence $D'$ lies in the spectrum of a quotient of the ring $R^{\ps,\ord}_1$ of \cite[6.1.1]{Pan22}, whose hypotheses hold by \ref{F1}, (R), the oddness of $\chi$ and the fact that $\chi$ is de Rham at $p$. This ring is finite over $\Lambda_F=\Lambda$ by \cite[Theorem~6.1.2(1)]{Pan22}, through the characters $\psi_v$, which correspond to the $\psi_{v,\mathrm s}$ on $D$.

As $\Lambda$ is a domain of dimension $1+d$, the last assertions follow.
\end{proof}

The points of $\Spec R^{\ps}$ at which the pseudo-representation is reducible as a pseudo-representation of $G_F$ form a closed subset of dimension at most $2$. Indeed, they are of the form $\psi+\chi\psi^{-1}$ with $\psi$ a character of $G_{F,\Sigma}$ lifting $1$, and the pro-$p$ completion of $G^{\mathrm{ab}}_{F,\Sigma}$ has $\Z_p$-rank $1$, by Leopoldt's conjecture for the abelian field $F$. Since $R^{\mathrm o}$ and $R^{\ps,\ord}$ are finite over $R^{\ps}$, the same bound holds for the reducible loci of their spectra.

\subsection{Partially ordinary Hecke algebras}\label{subsec:hecke}
We use the setting of \cite[§3]{Die26}. Let $B$ be the quaternion algebra over $F$ ramified exactly at the infinite places, $\psi=\chi\varepsilon$, and $U^p=\prod_{v\nmid p}U_v$, with $U_v=\GL_2(\cO_{F_v})$ for $v\notin\Sigma$ and $U_v$ the Iwahori subgroup for $v\in\Sigma\setminus\Sigma_p$. For $\xi'\in\Xi$ and $v\in\Sigma\setminus\Sigma_p$ we use the character $\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\mapsto\xi'_v(a/d\bmod v)$ of $U_v$, which is trivial on the centre and corresponds to the inertial pair $\xi'_v,\xi_v^{\prime-1}$ \cite[4.1.2]{Pan22}. Let $S_{\xi'}=S_{\psi,\xi'}(U^p)_{\mathfrak m}$ be the completed cohomology with these characters, localized at the Eisenstein maximal ideal of $1+\bar\chi$, and let $S^{\mathrm o}_{\xi'}=\Ord_P(S_{\xi'})$ be its ordinary part at the places of $\So$, where $P$ is the upper Borel subgroup at the places of $\So$ and the whole group at those of $\Sn$ \cite[§3.3]{Die26}. Let $\T^{\mathrm o}_{\xi'}$ be the closed image of the algebra generated by the operators $T_w$, $w\notin\Sigma$, and the full torus operators at the places of $\So$ (including the uniformizer operators $U_v$), acting on $S^{\mathrm o}_{\xi'}$, and let $\mathfrak m'$ be the maximal ideal at which the first torus character $\psi_{v,1}$ of \cite[§3.3]{Die26} reduces to $\bar\psi_v$ for every $v\in\So$. The comparison of $S^{\mathrm o}_{\xi'}$ with torsion ordinary parts and the finiteness properties of $\T^{\mathrm o}_{\xi',\mathfrak m'}$ are proved in Proposition~\ref{prop:dimT}.

The ordinary Galois identities are \cite[Lemma~3.4]{Die26}: there is a pseudo-representation over $\T^{\mathrm o}_{\xi'}$ with determinant $\chi$ which is $\psi_{v,1}$-ordinary at every $v\in\So$. Since $\psi$ need not be locally constant at $p$, its proof first passes to the finite order central character $\psi_0$, the Teichmüller lift of $\bar\psi$, by the twist by $\theta\circ\mathrm{Nrd}$ with $\theta^2=\psi_0\psi^{-1}$, and then transports the identities back; $\theta$ is not assumed to be de Rham. By \ref{F2}, $\psi$, hence $\theta$, is unramified at the places of $\Sigma\setminus\Sigma_p$, so the same $U^p$ and $\xi'$ can be used. Together with local--global compatibility at the places of $\Sigma\setminus\Sigma_p$ \cite[4.1.3]{Pan22}, this gives a surjection $R^{\mathrm o}\twoheadrightarrow\T^{\mathrm o}_{\xi',\mathfrak m'}$ sending $\psi_v$ to $\psi_{v,1}$ for $v\in\So$, surjective because $\T^{\mathrm o}_{\xi'}$ is topologically generated by the $T_w$ and the torus operators. A prime of $R^{\mathrm o}$ is \emph{o-pro-modular} if it lies in the image of $\Spec\T^{\mathrm o}_{\xi',\mathfrak m'}$ for some $\xi'\in\Xi$. An o-pro-modular prime thus records both the trace and the ordinary characters at the places of $\So$.

In \cite[§3.1]{Die26} the condition $\bar\chi|_{G_v}\neq1$ for $v\mid p$ is part of the standing assumptions. It is not used in the proofs of the results of \cite[§§2--4]{Die26} which we use, namely \cite[Lemmas~2.1, 2.3, 3.3, 3.4, 3.5 and Theorem~4.2]{Die26}: the proof of \cite[Lemma~3.4]{Die26} only involves automorphic forms of parallel weight $2$ and the first part of \cite[Lemma~2.3(1)]{Die26}, which does not involve residual characters; and the inputs from the theory of Paškūnas blocks in the proof of \cite[Theorem~4.2]{Die26} hold for every block, in particular for the block of $1\oplus1$ which occurs at the places of $\Sn$ in the trivial case \cite[§3]{Pan22}, \cite{Pas13}, \cite{PT21}. In \cite{Die26} the condition only enters through the pro-modularity theorem \cite[Theorem~5.5.1]{Zha25}, which is not used here.

\section{Local results and a lower bound for $C$}\label{sec:GW}

\begin{lemma}\label{lem:red}
Let $v\in\Sn$, and let $R^{\ps}_v$ be the deformation ring of the pseudo-representation $(1+\bar\chi)|_{G_v}$ with determinant $\chi|_{G_v}$.
\begin{enumerate}
\item In the generic case, there is $f_v\in R^{\ps}_v$ such that a deformation of $(1+\bar\chi)|_{G_v}$ with values in a field is reducible if and only if it kills $f_v$.
\item In the trivial case, $R^{\ps}_v\simeq\cO[[t_1,t_2,t_3]]$, and the kernel of the surjection
\[
R^{\ps}_v\widehat\otimes_\cO\Lambda_v\longrightarrow\Lambda_v,\qquad a\otimes b\longmapsto\phi_v(a)b,
\]
where $\phi_v:R^{\ps}_v\to\Lambda_v$ corresponds to $\psi\mapsto\psi+\chi\psi^{-1}$, is generated by the three elements $t_i\otimes1-1\otimes\phi_v(t_i)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(2) The first assertion is \cite[Corollary~9.13]{Pas13}, as used in \cite[7.3]{Pan22}. Section~9 of \cite{Pas13} assumes $p\geq3$, so this assertion also includes $p=3$. The quotient of $R^{\ps}_v\widehat\otimes_\cO\Lambda_v=\Lambda_v[[t_1,t_2,t_3]]$ by the three elements is $\Lambda_v$, and the map to $\Lambda_v$ is the given one.

(1) Since $\bar\chi|_{G_v}\neq1$, the universal Cayley--Hamilton algebra over $R^{\ps}_v$ is a generalized matrix algebra $\left(\begin{smallmatrix}R^{\ps}_v&B\\C&R^{\ps}_v\end{smallmatrix}\right)$. A pseudo-representation with values in a field is reducible if and only if it kills the image $BC$ of $B\otimes C$ \cite[§1.3--1.5]{BC09}. The minimal numbers of generators of $B$ and $C$ are at most $h^1(G_{\Q_p},\bar\chi)$ and $h^1(G_{\Q_p},\bar\chi^{-1})$ \cite[Theorem~1.5.5]{BC09}, \cite[Lemma~2.5]{Deo}. By the local Euler characteristic formula, $\bar\chi|_{G_v}\neq1$ and (a), $h^1(G_{\Q_p},\bar\chi^{\pm1})=1+h^0(\bar\chi^{\pm1})+h^0(\bar\chi^{\mp1}\omega)=1$. Hence $B=R^{\ps}_vb$ and $C=R^{\ps}_vc$, and $f_v=bc$ works. Compare \cite[Lemma~5.3.3]{Zha26}, where the same principal ideal is used to cut out the ordinary locus.
\end{proof}

\begin{lemma}\label{lem:h0}
Let $G$ be a group, $k$ a field, $\alpha\neq\beta$ and $\eta\neq1$ characters $G\to k^\times$, and $r=\left(\begin{smallmatrix}\alpha&*\\0&\beta\end{smallmatrix}\right)$ a non-split extension. If $H^0(G,\ad^0r\otimes\eta)\neq0$, then $\alpha\beta^{-1}=\eta^{-1}$.
\end{lemma}

\begin{proof}
A non-zero invariant is a $G$-equivariant map $X:V\to V\otimes\eta$, where $V=k^2$ with the action $r$. The representations $V$ and $V\otimes\eta$ have unique stable lines, both equal to the first basis line $L$, with characters $\alpha$ and $\alpha\eta$. If $X$ were invertible, it would map $L$ to $L$, so $\alpha=\alpha\eta$, which is impossible. Hence $X$ has rank $1$, its kernel and image are stable lines, so both are $L$. Then $X$ is a multiple of $\left(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\right)$, on which $G$ acts through $r$ by $\alpha\beta^{-1}$, so $\alpha\beta^{-1}=\eta^{-1}$.
\end{proof}

\begin{proposition}\label{prop:GW}
There is an irreducible component $C$ of $\Spec R^{\mathrm o}$ containing $x$ with $\dim C\geq1+2d-|\So|$.
\end{proposition}

\begin{proof}
We follow the proof of \cite[Lemma~5.4.1]{Zha25}. Let $\mathfrak r$ be the prime of $R^{\mathrm o}$ defined by $x$. It is one-dimensional and irreducible. After enlarging $\cO$, choose a $G_{F,\Sigma}$-stable lattice $\rho^\circ$ in $\rho$ whose reduction $\rhobar_b$ is a non-split extension of $\bar\chi$ by $1$ \cite[Lemma~2.13]{SW99}. By Lemma~\ref{lem:h0} with $\eta=\omega$, applied to $\alpha\beta^{-1}=\bar\chi^{-1}$, and by (a), we have $H^0(G_{F,\Sigma},\ad^0\rhobar_b(1))=0$; here $\omega|_{G_F}\neq1$, since $F\cap\Q(\zeta_p)$ is unramified at $p$ by \ref{F1}, hence equal to $\Q$. For $v\in\So$, saturate in $\rho^\circ$ the stable line of $\rho_v$ with character $\psi^{\cl}_v$, and let $\bar L_v$ be its reduction. Let $R_b$ be the ring which pro-represents deformations $\rho_R$ of $\rhobar_b$ with determinant $\chi$ and $\mathrm{tr}\rho_R|_{I_v}=\xi_v+\xi_v^{-1}$ for $v\in\Sigma\setminus\Sigma_p$, together with, for each $v\in\So$, a $G_v$-stable direct summand $L_v$ of rank one lifting $\bar L_v$, with no condition at the places of $\Sn$. In the generic case $L_v$ is unique if it exists, so $R_b$ is a quotient of the deformation ring $R_b^{\mathrm{univ}}$ of $\rhobar_b$ without local conditions; in the trivial case $L_v$ is an additional datum, as in \cite[6.2.1]{Pan22}.

The local framed rings are as follows.
\begin{itemize}
\item For $v\in\So$: the ordinary ring $R^\Delta_v$ of \cite[5.3.8(1)]{Pan22} in the generic case, and the ring $R^{\Delta,\bar L_v}_{v,\rhobar_b}$ of \cite[6.2.1]{Pan22} in the trivial case, which parametrize framed lifts together with a stable direct summand of rank one lifting $\bar L_v$. In both cases, conjugating the summand to the first basis line by a lower unipotent matrix gives $R^\Delta_v\simeq R^B_v[[n]]$, where $R^B_v$ parametrizes lifts to the upper Borel subgroup. Its obstruction group $H^2(G_{\Q_p},\mathfrak b^0)$ is dual to $H^0(G_{\Q_p},(\mathfrak b^0)^\vee(1))$, whose Jordan--Hölder factors are $\omega$ and $\omega\bar\chi^{\pm1}$, both non-trivial by (a) (in the trivial case they are all equal to $\omega$). Hence $R^\Delta_v$ is formally smooth over $\cO$ of relative dimension $5$ (compare \cite[Lemmas~5.3.9 and~6.2.2]{Pan22}; the latter treats the marked line when the residual semisimplification is trivial).
\item For $v\in\Sn$: the unrestricted framed ring, formally smooth of relative dimension $6$, since the Jordan--Hölder factors of $\ad^0\rhobar_b(1)$ are $\omega$, $\omega\bar\chi$ and $\omega\bar\chi^{-1}$, all non-trivial by (a).
\item For $v\in\Sigma\setminus\Sigma_p$: the ring $R_{v,\xi_v}$ of \cite[4.2.1]{Pan22}, equidimensional of dimension $4$ and $\cO$-flat \cite[Lemma~4.2.10]{Pan22}.
\end{itemize}
By \cite[Corollary~2.3.5]{CHT08}, as in \cite[Lemma~5.4.4]{Pan22}, the framed version of $R_b$ is a quotient of a power series ring in $g$ variables over the completed tensor product $R_{\mathrm{loc}}$ of these rings by $r$ relations (the presentation for the unrestricted local rings at $\So$ is preserved by the base change to the rings $R^\Delta_v$, which are algebras over them), with $g-r=|\Sigma|-1-d-h^0(G_{F,\Sigma},\ad^0\rhobar_b(1))=|\Sigma|-1-d$. Removing the $4|\Sigma|-1$ framing variables, which is possible since $\rhobar_b$ is a non-split extension of distinct characters, so that its endomorphisms are scalars, every minimal prime $Q$ of $R_b$ satisfies
\[
\dim R_b/Q\geq1+5|\So|+6|\Sn|+3(|\Sigma|-d)+(|\Sigma|-1-d)-(4|\Sigma|-1)=1+2d-|\So|.
\]
Let $\mathfrak r_b$ be the prime of $R_b$ defined by $\rho^\circ$ and the saturated lines, and choose a minimal prime $Q\subset\mathfrak r_b$. Since the reducible locus is closed and does not contain $\mathfrak r_b$, the representation at $Q$ is irreducible. The universal object over $R_b$ defines a map $R^{\mathrm o}\to R_b$, sending $\psi_v$ to the character by which $G_v$ acts on $L_v$ (a stable summand gives ordinarity by \cite[Lemma~2.3(1)]{Die26}). Let $Q'$ be the pull-back of $Q$ to $R_b^{\mathrm{univ}}$, and $\mathfrak r'$ that of $\mathfrak r_b$. We claim that $\dim R_b^{\mathrm{univ}}/Q'\geq\dim R_b/Q$. In the generic case $R_b$ is a quotient of $R_b^{\mathrm{univ}}$ and this is clear. In general, at $\mathfrak r_b$ the two Jordan--Hölder characters of $\rho_v$, $v\in\So$, are distinct, because their Hodge--Tate numbers are distinct, so by Hensel's lemma the characteristic polynomial of $\rho(\sigma_0)$, for a suitable $\sigma_0\in G_v$, has two roots in the completion $\widehat{(R_b^{\mathrm{univ}})}_{\mathfrak r'}$, distinct modulo its maximal ideal, and the corresponding eigenline is the unique stable summand lifting the $\psi^{\cl}_v$-line \cite[Lemma~2.3(1)]{Die26}. Hence $\widehat{(R_b^{\mathrm{univ}})}_{\mathfrak r'}\to\widehat{(R_b)}_{\mathfrak r_b}$ is surjective, and so $\dim(R_b^{\mathrm{univ}}/Q')_{\mathfrak r'}\geq\dim(R_b/Q)_{\mathfrak r_b}$, as both sides are the dimensions of the completions and $\widehat{(R_b/Q)}_{\mathfrak r_b}$ is a quotient of $\widehat{(R_b^{\mathrm{univ}}/Q')}_{\mathfrak r'}$. Since $R_b^{\mathrm{univ}}/Q'$ and $R_b/Q$ are complete local domains, hence catenary, and $\mathfrak r'$, $\mathfrak r_b$ are one-dimensional, the claim follows. By \cite[Proposition~2.2.5(2)]{Zha25} (that is, \cite[Corollary~2.3.6]{Pan22}), the pull-back $P_0$ of $Q'$ to $R^{\ps}$ satisfies $\dim R^{\ps}/P_0\geq\dim R_b^{\mathrm{univ}}/Q'$. Let $P$ be the pull-back of $Q$ to $R^{\mathrm o}$. Then $P\cap R^{\ps}=P_0$, and $R^{\mathrm o}/P$ is integral over $R^{\ps}/P_0$, since $R^{\mathrm o}$ is finite over $R^{\ps}$, so that $\dim R^{\mathrm o}/P=\dim R^{\ps}/P_0\geq1+2d-|\So|$. As $P\subset\mathfrak r$, any irreducible component of $\Spec R^{\mathrm o}$ containing $V(P)$ has the required properties.
\end{proof}

We fix such a component $C$, with its reduced structure. Since $x\in C$ has characteristic $0$, $C$ is flat over $\cO$, and $C[1/p]$ is irreducible.

\section{Places of Steinberg type}\label{sec:St}

\begin{lemma}\label{lem:St}
Let $v\in\Sigma_{\St}$ and put $P_v=(1+q_v)^2\chi(\phi_v)-q_v\,T(\phi_v)^2$, a function on $\Spec R^{\mathrm o}$.
\begin{enumerate}
\item $P_v$ vanishes on $C$.
\item Let $y\in C[1/p]$ be a closed point such that $\rho_y$ is irreducible and arises from a cuspidal automorphic representation $\pi$ of $\GL_2(\mathbb A_F)$. Then $\pi_v$ is a twist of the Steinberg representation, $\rho_y|_{G_v}$ is of Steinberg type, and $H^0(G_v,\ad^0\rho_y(1))=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For a closed point $z$ of $\Spec R^{\mathrm o}[1/p]$, $\rho_z|_{I_v}$ has trace $2$, hence is unipotent, and it factors through the tame inertia group since the wild inertia group is pro-$\ell$. If $a,b$ are the eigenvalues of $\rho_z(\phi_v)$, then $ab=\chi(\phi_v)$ and
\[
P_v(z)=(1+q_v)^2ab-q_v(a+b)^2=(a-q_vb)(b-q_va).
\]

(1) Let $Z_N\subset C[1/p]$ be the closed subset of points $z$ with $T_z(\sigma_vg)=T_z(g)$ for all $g\in G_{F,\Sigma}$. If $\rho_z$ is irreducible, then $\rho_z(G_{F,\Sigma})$ spans $M_2$, and the trace form is non-degenerate, so $z\in Z_N$ if and only if $\rho_z(\sigma_v)=1$, that is, if and only if the monodromy of $\rho_z|_{G_v}$ vanishes. Hence $x\notin Z_N$. Let $U\subset C[1/p]$ be the open subset of irreducible points not in $Z_N$. It contains $x$, so it is dense in $C[1/p]$. For $z\in U$, the Weil--Deligne representation of $\rho_z|_{G_v}$ has non-zero monodromy, so the ratio of the eigenvalues of $\rho_z(\phi_v)$ is $q_v^{\pm1}$, and $P_v(z)=0$. As $C[1/p]$ is reduced and Jacobson, $P_v$ vanishes on $C[1/p]$, hence on $C$, which is $\cO$-flat.

(2) By (1), the semisimplification of $\rho_y|_{G_v}$ is $\nu_1\oplus\nu_2$ with $\nu_1,\nu_2$ unramified and $\nu_1\nu_2^{-1}=\varepsilon^{\pm1}$. By local--global compatibility up to semisimplification \cite{Car86,Tay89,Jar97}, the Langlands parameter of $\pi_v$ has semisimplification a sum of two characters with ratio $|\cdot|^{\pm1}$. As $\pi_v$ is irreducible and generic, it is a twist of the Steinberg representation, which is square integrable. Since $\pi$ is then square integrable at a finite place, full local--global compatibility at $v$, including the monodromy operator, holds by Carayol's theorem \cite[Théorème~(A)]{Car86}. Hence $\rho_y|_{G_v}$ is a non-split extension $\left(\begin{smallmatrix}\nu\varepsilon&*\\0&\nu\end{smallmatrix}\right)$. By Lemma~\ref{lem:h0} with $\eta=\varepsilon|_{G_v}$, a non-zero element of $H^0(G_v,\ad^0\rho_y(1))$ would force $\varepsilon=\varepsilon^{-1}$ on $G_v$, which is false since $\varepsilon(\phi_v)=q_v$ and $q_v^2\neq1$.
\end{proof}

\section{Classical points of the fully ordinary subfamily}\label{sec:classical}

\subsection{The subfamily}
Let $A_C=\cO(C)=R^{\mathrm o}/\mathfrak q$, where $\mathfrak q$ is the minimal prime of $R^{\mathrm o}$ defining $C$; it is a complete local domain of dimension at least $1+2d-|\So|$ by Proposition~\ref{prop:GW}. For $v\in\Sn$, the restriction $T|_{G_v}$ of the universal pseudo-representation is a deformation of $(1+\bar\chi)|_{G_v}$ with determinant $\chi|_{G_v}$. By the universal property of $R^{\ps}_v$, it is induced by a unique local homomorphism $r_v:R^{\ps}_v\to R^{\ps}$. We now cut $C$ by the reducibility conditions at the places of $\Sn$; the two cases differ.

\emph{The generic case.} Denote also by $f_v\in A_C$ the image of the element $f_v$ of Lemma~\ref{lem:red}(1) under the composite
\[
R^{\ps}_v\xrightarrow{\ r_v\ }R^{\ps}\twoheadrightarrow R^{\mathrm o}\twoheadrightarrow R^{\mathrm o}/\mathfrak q=A_C .
\]
By Lemma~\ref{lem:red}(1), a point $z$ of $C$ lies in $V(f_v)$ if and only if $T_z|_{G_v}$ is reducible. The element $f_v$ lies in the maximal ideal of $A_C$, since the residual pseudo-representation is reducible. By Krull's height theorem, a minimal prime $\mathfrak D$ of $(f_v)_{v\in\Sn}$ satisfies
\[
\dim A_C/\mathfrak D\geq\dim A_C-|\Sn|\geq1+2d-|\So|-|\Sn|=1+d.
\]
Let $D=\Spec A_C/\mathfrak D$, with its reduced structure. Its points are reducible at every place above $p$: at the places of $\So$ because $C\subset\Spec R^{\mathrm o}$, and at those of $\Sn$ by Lemma~\ref{lem:red}(1). Hence $D$ is an irreducible closed subset of $\Spec R^{\ps,\ord}$, contained in $C$.

\emph{The trivial case.} Following \cite[7.3]{Pan22}, put
\[
B_C=A_C\,\widehat\otimes_\cO\,\widehat\bigotimes_{v\in\Sn}\Lambda_v ,
\]
a power series ring in $2|\Sn|$ variables over $A_C$, hence a complete local domain of dimension $\dim A_C+2|\Sn|$. For $v\in\Sn$, let $g_{v,1},g_{v,2},g_{v,3}\in B_C$ be the images of the three generators of Lemma~\ref{lem:red}(2) under the map $R^{\ps}_v\widehat\otimes_\cO\Lambda_v\to B_C$ induced by $r_v$ and by the inclusion of $\Lambda_v$. They lie in the maximal ideal of $B_C$, and the quotient $B_C/(g_{v,i})_{v,i}$ is the ring of the tuples $(T;(\psi_v)_{v\mid p})$ with $(T;(\psi_v)_{v\in\So})$ in $C$ and $T|_{G_v}=\psi_v+\chi\psi_v^{-1}$ for $v\in\Sn$, that is, the pull-back of $C$ to $\Spec R^{\ps,\ord}$. By Krull's height theorem, a minimal prime $\mathfrak D$ of $(g_{v,i})_{v,i}$ satisfies
\[
\dim B_C/\mathfrak D\geq\dim A_C+2|\Sn|-3|\Sn|\geq1+2d-|\So|-|\Sn|=1+d.
\]
Let $D=\Spec B_C/\mathfrak D$, with its reduced structure. It is an irreducible closed subset of $\Spec R^{\ps,\ord}$, whose points are reducible at every place above $p$, and its image in $\Spec R^{\mathrm o}$, under the finite map $\Spec R^{\ps,\ord}\to\Spec R^{\mathrm o}$, is contained in $C$.

\medskip
In both cases, $D$ is an irreducible closed subset of $\Spec R^{\ps,\ord}$ of dimension at least $1+d$, whose image in $\Spec R^{\mathrm o}$ lies in $C$. Since $1+d>2$ and the reducible locus of $\Spec R^{\ps,\ord}$ has dimension at most $2$ (§\ref{subsec:def}), the irreducible points form a dense open subset $D^{\mathrm{irr}}$ of $D$.

\begin{lemma}\label{lem:sign}
For every $v\in\Sn$ there is $\psi_{v,\mathrm s}\in\{\psi_v,\chi\psi_v^{-1}\}$ such that $T$ is $\psi_{v,\mathrm s}$-ordinary on $D$. For $v\in\So$ put $\psi_{v,\mathrm s}=\psi_v$.
\end{lemma}

\begin{proof}
For $z\in D^{\mathrm{irr}}$ and $v\in\Sn$, $\rho_z|_{G_v}$ is reducible, with Jordan--Hölder characters $\psi_v(z)$ and $\chi\psi_v(z)^{-1}$, so one of them is a subcharacter (if they are equal, both are). A stable line gives ordinarity \cite[Lemma~2.3(1)]{Die26}, so $T_z$ is $\psi_v$-ordinary or $\chi\psi_v^{-1}$-ordinary. Both conditions are closed, and $D^{\mathrm{irr}}$ is irreducible and dense in $D$.
\end{proof}

By Lemma~\ref{lem:finite}, $\dim D=1+d$, and $D$ is finite over, and surjective onto, $\Spec\Lambda$, through the characters $\psi_{v,\mathrm s}$.

\begin{definition}\label{def:good}
A closed point $y$ of $D[1/p]$ is \emph{good} if:
\begin{enumerate}
\item for every $v\mid p$, $\psi_{v,\mathrm s}(y)$ is de Rham, of Hodge--Tate number $h_v$, and $\HT(\chi\psi_{v,\mathrm s}(y)^{-1})\geq h_v+2$;
\item $\rho_y$ is absolutely irreducible.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:dense}
Good points are Zariski dense in $D$.
\end{lemma}

\begin{proof}
The characters $\psi_{v,\mathrm s}|_{\Art(1+p\Z_p)}$ are, up to the automorphism of Lemma~\ref{lem:finite}, the coordinates of $D\to\Spec\Lambda$. Their restrictions to $\Art(\Z_p^\times)$ differ from them by a fixed character of finite order. Hence condition (1) holds at every point above the set of points of $\Spec\Lambda[1/p]$ at which $\psi_{v,\mathrm s}|_{1+p\Z_p}$ is $u\mapsto u^{-h_v}$ with $h_v\in\Z$ and $2h_v\leq\HT(\chi)-2$. This set is Zariski dense in $\Spec\Lambda$. Since $D\to\Spec\Lambda$ is finite and surjective and $D$ is irreducible of the same dimension, its inverse image is dense in $D$: if it were contained in a proper closed subset, the image of that subset would be closed of dimension $<1+d$ and would contain a dense set.

The points with $\rho_z$ reducible form a proper closed subset, so good points are dense.
\end{proof}

\subsection{Good points are o-pro-modular}

\begin{proposition}\label{prop:hida}
Let $y$ be a good point. Then:
\begin{enumerate}
\item $\rho_y$ is the Galois representation of a regular algebraic cuspidal automorphic representation $\pi$ of $\GL_2(\mathbb A_F)$, ordinary at every $v\mid p$; if $\pi$ has CM by a quadratic extension $K/F$, then $K\not\subset F(\mu_{p^\infty})$, and in the generic case $\pi$ does not have CM;
\item for every $v\in\So$, $\psi_v(y)$ is the classical character of $\rho_y|_{G_v}$, that is, the Jordan--Hölder character with the smaller Hodge--Tate number;
\item the image of $y$ in $\Spec R^{\mathrm o}$ is o-pro-modular.
\end{enumerate}
\end{proposition}

\begin{proof}
For $v\mid p$, $\rho_y|_{G_v}$ is an extension of $\chi\psi_{v,\mathrm s}(y)^{-1}$ by $\psi_{v,\mathrm s}(y)$, by Lemma~\ref{lem:sign} and \cite[Lemma~2.3]{Die26}. It is de Rham by \cite[Lemma~2.1]{Die26}, since both characters are de Rham and the subcharacter has the smaller Hodge--Tate number. This proves (2), as $\psi_{v,\mathrm s}=\psi_v$ for $v\in\So$. In the generic case, by \cite[Theorem~5.1.2(2)]{Pan22} (see \cite[Theorem~4.2.3]{Zha25} for $p=3$), $\rho_y$ comes from a twist of a Hilbert modular form. Here the subcharacter in the statement of the theorem is the actual character $\psi_{v,\mathrm s}(y)$; its reduction is allowed to be either $1$ or $\bar\chi|_{G_v}$, independently at each $v$, and the local representation is allowed to split. This is the generalization stated at the beginning of \cite[Section~5]{Pan22} and implemented in \cite[5.7.12]{Pan22}. In the trivial case the same follows from \cite[Theorem~6.1.2(2)]{Pan22}, applied, as in the proof of Lemma~\ref{lem:finite}, after the involutions $\psi_v\mapsto\chi\psi_v^{-1}$ at the places where $\psi_{v,\mathrm s}=\chi\psi_v^{-1}$, so that the characters of loc.\ cit.\ are the $\psi_{v,\mathrm s}(y)$. This gives $\pi$ as in (1). In the generic case $\pi$ does not have CM, since $\rho_y$ is not induced (Remark~\ref{rem:induced}). Suppose that $\pi$ has CM by $K/F$ with $K\subset F(\mu_{p^\infty})$, so that $\rho_y\simeq\Ind_{G_K}^{G_F}\theta$. Since $F_v=\Q_p$ for $v\mid p$, the extension $F(\mu_{p^\infty})/F$ is totally ramified at $v$, hence so is $K/F$. As $\rho_y|_{G_v}$ is reducible, the character $\theta$ of $G_{K_w}$, $w\mid v$, extends to $G_v$, and the Jordan--Hölder characters of $\rho_y|_{G_v}=\Ind_{G_{K_w}}^{G_v}\theta$ are the two extensions, which differ by the quadratic character of $K_w/F_v$ and therefore have the same Hodge--Tate number. This contradicts Definition~\ref{def:good}(1) (compare \cite[proof of Corollary~5.3.9]{Zha26}).

For (3), choose at each $v\in\So$ the nearly ordinary refinement of $\pi_v$ corresponding to the Jordan--Hölder character of smaller Hodge--Tate number, using the weight-normalized torus operators at sufficiently deep $p$-power level \cite[§5.2.1]{Pan22}. By ordinary local--global compatibility \cite[§5.2.2]{Pan22}, \cite[Theorem~2]{Wil88}, the full torus eigencharacter, including its value on a uniformizer, is $\psi_v(y)$; the distinct Hodge--Tate numbers select this character even when $\rho_y|_{G_v}$ is split, and the argument applies to ramified as well as unramified local characters. By local--global compatibility at the places of $\Sigma\setminus\Sigma_p$, $\pi_v$ has nonzero vectors under the Iwahori subgroup with character $\xi'_v$, for some $\xi'\in\Xi$. As $d$ is even, the Jacquet--Langlands correspondence gives automorphic forms on $B^\times$. Their ordinary stabilization at the places of $\So$ gives, by Hida theory \cite{Hid89}, \cite[§5.2]{Pan22} and the comparison with torsion ordinary parts of Proposition~\ref{prop:dimT} (see also \cite[Lemma~3.3]{Die26}), an eigenvector in $S^{\mathrm o}_{\xi'}\otimes E$ with Hecke eigenvalues $\mathrm{tr}\,\rho_y(\Frob_w)$ and diamond characters $\psi_v(y)$, $v\in\So$. At the places of $\Sn$ it contributes locally algebraic vectors \cite[3.2.10]{Pan22}. Hence $y$ is o-pro-modular.
\end{proof}

\subsection{Good points are regular}

\begin{proposition}\label{prop:smooth}
Let $y$ be a good point and $\mathfrak p_y$ the prime of $R^{\mathrm o}$ defined by its image in $\Spec R^{\mathrm o}$. Then the local ring $R^{\mathrm o}_{\mathfrak p_y}$ is regular of dimension $2d-|\So|$. Consequently $C$ is the unique irreducible component of $\Spec R^{\mathrm o}$ containing $y$, and $\dim C=1+2d-|\So|$.
\end{proposition}

\begin{proof}
Let $k=k(y)$ and $V=\ad^0\rho_y$. Since $y\in C$, $\dim R^{\mathrm o}_{\mathfrak p_y}\geq\dim C-1\geq2d-|\So|$, as $C$ is the spectrum of an $\cO$-flat complete local domain and $\mathfrak p_y$ has coheight $1$. It therefore suffices to show that the tangent space $t_y$ of $R^{\mathrm o}_{\mathfrak p_y}$, a $k$-vector space, has dimension at most $2d-|\So|$. A regularity statement of the same kind at ordinary regular automorphic points, also based on \cite{NT23}, is \cite[Corollary~5.3.9 and Lemma~5.3.11]{Zha26}. In the trivial case the marked characters introduce no extra tangent directions at $y$. For $v\in\So$, choose $\sigma_v\in G_v$ on which $\psi_v(y)$ and $\chi\psi_v(y)^{-1}$ differ; they are distinct, having distinct Hodge--Tate numbers. Hensel's lemma determines the root lifting $\psi_v(y)(\sigma_v)$, and its spectral projector determines the marked line whenever the prescribed ordinarity equations hold \cite[Lemma~2.3(1)]{Die26}. Consequently the map from the completed local pseudo-deformation ring to the completed local ring of $R^{\mathrm o}$ at $y$ is surjective: it identifies the latter with the quotient imposing the tame and prescribed ordinary conditions. It is not an identification with the unrestricted pseudo-deformation ring. This gives the tangent-space comparison in Step~1. As usual, one may extend the finite coefficient field to $k(y)$ in making this comparison.

\emph{Step 1: $t_y$ as a Selmer group.} Elements of $t_y$ are continuous homomorphisms $R^{\mathrm o}\to k[\epsilon]$ lifting $y$ (cf.\ \cite[§2.3]{Kis09b}), that is, pseudo-representations $G_{F,\Sigma}\to k[\epsilon]$ with determinant $\chi$ lifting $\mathrm{tr}\,\rho_y$ and satisfying the conditions of Definition~\ref{def:rings}. As $\rho_y$ is absolutely irreducible, these are traces of deformations of $\rho_y$ to $k[\epsilon]$, unique up to conjugation \cite[Theorem~1.4.4]{BC09}. For $v\in\So$, the $\psi_v$-ordinarity of the trace is equivalent, at the irreducible prime $\mathfrak p_y$, to the existence of a $G_v$-stable direct summand of rank one with character lifting $\psi_v(y)$ \cite[Lemma~5.3.3 and 5.3.8(2)]{Pan22}. Hence $t_y$ is contained in the Selmer group $H^1_{\mathcal L}(F,V)$ of classes unramified outside $\Sigma$ with local conditions:
\begin{itemize}
\item $\mathcal L_v=\mathrm{im}\big(H^1(G_v,\mathfrak b_v^0)\to H^1(G_v,V)\big)$ for $v\in\So$, where $\mathfrak b_v^0\subset V$ is the stabilizer of the $\psi_v(y)$-line;
\item $\mathcal L_v=H^1(G_v,V)$ for $v\in\Sigma\setminus\So$.
\end{itemize}

\emph{Step 2: local terms.} Let $v\mid p$ and write $\rho_y|_{G_v}$ as an extension of $\psi'=\chi\psi_{v,\mathrm s}(y)^{-1}$ by $\psi=\psi_{v,\mathrm s}(y)$, and put $m=\HT(\psi')-\HT(\psi)\geq2$ (Definition~\ref{def:good}(1)). The Jordan--Hölder factors of $V(1)$ have Hodge--Tate numbers $-1$, $-m-1$ and $m-1$, all non-zero, so $H^0(G_v,V(1))=0$. For $v\in\Sn$ this gives $h^1(G_v,V)-h^0(G_v,V)=3$. For $v\in\So$, $Q_v=V/\mathfrak b^0_v\simeq\psi'\psi^{-1}$ has Hodge--Tate number $m>0$, so $H^0(G_v,Q_v)=0$, $\mathcal L_v\simeq H^1(G_v,\mathfrak b^0_v)$ and $H^0(G_v,\mathfrak b^0_v)=H^0(G_v,V)$. The factors of $(\mathfrak b_v^0)^\vee(1)$ have Hodge--Tate numbers $-1$ and $m-1$, so $H^2(G_v,\mathfrak b^0_v)=0$, and $\dim\mathcal L_v-h^0(G_v,V)=2$ by the local Euler characteristic formula. Moreover $D_{\mathrm{dR}}(Q_v)/\mathrm{Fil}^0=0$, so $H^1_f(G_v,Q_v)=0$ \cite[Corollary~3.8.4]{BK90}, and by functoriality $H^1_f(G_v,V)\subset\ker\big(H^1(G_v,V)\to H^1(G_v,Q_v)\big)=\mathcal L_v$.

Let $v\in\Sigma\setminus\Sigma_p$. If $\xi_v\neq1$, then $\rho_y|_{G_v}\simeq\mu_1\oplus\mu_2$ with $\mu_1\mu_2^{-1}$ ramified, so the factors $\varepsilon$, $\varepsilon\mu_1\mu_2^{-1}$, $\varepsilon\mu_2\mu_1^{-1}$ of $V(1)$ are non-trivial and $H^0(G_v,V(1))=0$. If $v\in\Sigma_{\St}$, then $H^0(G_v,V(1))=0$ by Lemma~\ref{lem:St}(2). In both cases $h^1(G_v,V)-h^0(G_v,V)=h^2(G_v,V)=0$.

\emph{Step 3: the global estimate.} Let $\mathcal L^\perp_v\subset H^1(G_v,V(1))$ be the annihilators under local Tate duality, and $H^1_{\mathcal L^\perp}(F,V(1))$ the dual Selmer group, with unramified conditions at the places outside $\Sigma$. By Step~2, $\mathcal L^\perp_v=0$ for $v\in\Sigma\setminus\So$, and $\mathcal L^\perp_v\subset H^1_f(G_v,V)^\perp=H^1_f(G_v,V(1))$ for $v\in\So$ \cite[Proposition~3.8]{BK90}. Hence $H^1_{\mathcal L^\perp}(F,V(1))\subset H^1_f(F,V(1))$. By the Greenberg--Wiles formula \cite[Theorem~2.19]{DDT97}, using $H^0(F,V)=H^0(F,V(1))=0$ and $h^0(G_v,V)=1$ for the $d$ real places $v$,
\[
h^1_{\mathcal L}(F,V)-h^1_{\mathcal L^\perp}(F,V(1))=\sum_{v\in\Sigma\setminus\Sigma_\infty}\big(\dim\mathcal L_v-h^0(G_v,V)\big)-d=2|\So|+3|\Sn|-d=2d-|\So|.
\]
The same formula, applied to the Bloch--Kato conditions, which are mutually orthogonal, gives
\[
h^1_f(F,V)-h^1_f(F,V(1))=\sum_{v\mid p}\dim D_{\mathrm{dR}}(V)/\mathrm{Fil}^0-d=0,
\]
using $\dim H^1_f(G_v,V)=h^0(G_v,V)+\dim D_{\mathrm{dR}}(V)/\mathrm{Fil}^0$ for $v\mid p$ and $\dim H^1_f(G_v,V)=h^0(G_v,V)$ for $v\nmid p$ \cite[Corollary~3.8.4]{BK90}, and $\dim D_{\mathrm{dR}}(V)/\mathrm{Fil}^0=1$ for $v\mid p$, since the Hodge--Tate weights of $\rho_y|_{G_v}$ are distinct. By \cite[Theorem~5.4]{NT23} (see \cite[Theorem~5.3.8]{Zha26}), $H^1_f(F,\ad\rho_y)=0$, as $\pi$ is regular algebraic and either does not have CM or has CM by a quadratic extension $K/F$ with $K\not\subset F(\mu_{p^\infty})$ (Proposition~\ref{prop:hida}(1)); in the generic case \cite[Theorem~B]{NT23} suffices. Hence $H^1_f(F,V)=0$, so $H^1_f(F,V(1))=0$ and $H^1_{\mathcal L^\perp}(F,V(1))=0$. Therefore $\dim t_y\leq h^1_{\mathcal L}(F,V)=2d-|\So|$.

\emph{Conclusion.} $R^{\mathrm o}_{\mathfrak p_y}$ is a regular local ring, hence a domain, so exactly one minimal prime $\mathfrak q$ of $R^{\mathrm o}$ is contained in $\mathfrak p_y$. Since $y\in C$, $C=\Spec R^{\mathrm o}/\mathfrak q$. As $R^{\mathrm o}/\mathfrak q$ is a complete local domain, it is catenary, and $\dim C=\dim R^{\mathrm o}_{\mathfrak p_y}+1=1+2d-|\So|$.
\end{proof}

\begin{remark}\label{rem:induced}
In the generic case, good points are not induced from a character of an index two subgroup of $G_F$. Indeed, if $\rho_y\simeq\Ind_{G_K}^{G_F}\theta$, then $\rhobar^{ss}\simeq\rhobar^{ss}\otimes\eta_{K/F}$, so $\eta_{K/F}\equiv\bar\chi$ and, since $\bar\chi|_{G_{F_v}}\neq1$, no place above $p$ splits in $K$. For $v\mid p$, $\rho_y|_{G_v}$ is then induced from a quadratic extension of $\Q_p$ and is reducible, so it is $\mu\oplus\mu\eta$ with $\eta$ quadratic, which contradicts the distinctness of the Hodge--Tate numbers in Definition~\ref{def:good}(1). In the trivial case this argument does not apply: if $\bar\chi$ is quadratic, $K=F(\bar\chi)$ is a CM field in which every place above $p$ splits, and $D$ may consist of points induced from $K$, i.e.\ it may be a CM family. Such points are allowed in Propositions~\ref{prop:hida} and~\ref{prop:smooth}.
\end{remark}

\section{The dimension of partially ordinary Hecke algebras}\label{sec:dimT}

\begin{proposition}\label{prop:dimT}
Let $\xi'\in\Xi$. Every minimal prime $\mathfrak p$ of $\T^{\mathrm o}_{\xi',\mathfrak m'}$ has characteristic $0$, and $\dim\T^{\mathrm o}_{\xi',\mathfrak m'}/\mathfrak p\geq1+2d-|\So|$. Moreover $S^{\mathrm o}_{\xi'}/\varpi^a\simeq\Ord_P(S_{\xi'}/\varpi^a)$ for every $a\geq1$, and every closed point $\mathfrak P$ of $\T^{\mathrm o}_{\xi',\mathfrak m'}[1/p]$ occurs: $(S^{\mathrm o}_{\xi'}\otimes E)[\mathfrak P]\neq0$, after enlarging $E$.
\end{proposition}

\begin{proof}
This is \cite[Theorem~3.6.1]{Pan22}, which gives the bound $1+2d$ for the full Hecke algebra, with completed cohomology replaced by its ordinary part at $\So$; we give the details of the changes. Write $n=|\Sn|$, $o=|\So|$, $\T=\T^{\mathrm o}_{\xi',\mathfrak m'}$ and $M=(S^{\mathrm o}_{\xi'}\otimes E/\cO)^\vee$, localized at $\mathfrak m'$. By (a), the blocks at the places of $\Sn$ are not the exceptional block of \cite{PT21} for $p=3$. In the trivial case they are the blocks of $1\oplus1$, which are treated in \cite[§3]{Pan22} (see \cite[7.3]{Pan22}, where they are used). For $p=3$, one may also use \cite[Theorem~3.3.3 and Corollary~3.3.10]{Zha25} instead of \cite[Theorems~3.5.5 and~3.6.1]{Pan22}.

\emph{Freeness and reduction.} Put $V=S_{\psi,\xi'}(U^p,E/\cO)_{\mathfrak m}$ and $W=\Ord_PV$. Choose sufficiently small compact open subgroups at $p$, with an Iwahori decomposition at the places of $\So$; the upper unipotent subgroup $N_0$ may be taken as small as necessary without changing $\Ord_P$ \cite[Lemma~3.1.11]{Eme10a}. After a continuous determinant twist trivializing the central character on the compact centres (it exists since $p$ is odd, commutes with $\Ord_P$ and changes each ordinary operator by a unit), and identifying the compact quotients by the centres with determinant-one complements via $g\mapsto(\det g)^{-1/2}g$, the compact group has an Iwahori decomposition $I=\bar N_*HN_0$ with
\[
H=(K_{\mathrm n}/Z_{\mathrm n})\times(T_{\mathrm o}/Z_{\mathrm o}),\qquad\dim H=3n+o,
\]
where $K_{\mathrm n}$ is compact open in $\prod_{v\in\Sn}\GL_2(\Q_p)$, $T_{\mathrm o}$ is a compact open subgroup of the torus at $\So$, $Z_{\mathrm n},Z_{\mathrm o}$ are their scalar subgroups, and $H$ is chosen uniform pro-$p$. By \cite[Proposition~3.2.4 and §3.7]{Pan22}, $V|_I$ is a direct summand of $C^\infty(I,E/\cO)^r$. As a right $HN_0$-space $I=\bar N_*\times HN_0$, so this module is smoothly coinduced from the divisible, hence injective, $\cO$-module $C^\infty(\bar N_*,E/\cO)$; hence $V|_{HN_0}$ is injective, and $V^{N_0}$ is injective over $H$, since taking $N_0$-invariants is right adjoint to the exact inflation from $H$. Choose the cofinal normal compact subgroups used in the proof of \cite[Theorem~3.3.3]{Eme10a}, and put $I_{i,j}=\bar N_iH_jN_0$ for $i\geq j$. The modules $V[\varpi^a]^{I_{i,j}}$ are finite, exhaust $V^{N_0}$ as $a,i,j$ vary, and are stable under each $U_v$, $v\in\So$: apply \cite[Lemma~3.3.2]{Eme10a} with the two subgroups equal to $I_{i,j}$. Each $U_v$ commutes with $H$. On every such finite module the powers $U_v^{k!}$ eventually equal the Fitting projector onto its invertible part, and these projectors are compatible with inclusions. Their product therefore gives an $H$-equivariant idempotent $e$ on $V^{N_0}$. The canonical evaluation map identifies its image with $W$ by \cite[Lemmas~3.1.5--3.1.7 and Theorem~3.3.3]{Eme10a}. Hence $W$ is an injective direct summand of $V^{N_0}$. By admissibility $W^\vee$ is finitely generated over $\cO[[H]]$, and by injectivity it is projective, hence free, as $\cO[[H]]$ is local. In particular $W$ is divisible, so left exactness and $S^{\mathrm o}_{\xi'}=T_\varpi W$ \cite[Definition~3.4.1]{Eme10a} give
\[
S^{\mathrm o}_{\xi'}/\varpi^a\simeq W[\varpi^a]=\Ord_P(S_{\xi'}/\varpi^a).
\]
Localization at $\mathfrak m'$ is a direct summand, so $M/\varpi\simeq\Lambda'^{\oplus r}$ with $\Lambda'=\F[[H]]$.

\emph{The relative block module.} Let $\mathcal B_{\mathrm n}$ be the product of the blocks of $\prod_{v\in\Sn}\GL_2(\Q_p)$ attached to the residual pseudo-representation, with projective generator $P_{\mathcal B_{\mathrm n}}$ and endomorphism ring $E_{\mathcal B_{\mathrm n}}$, and put $\mathbf m^{\mathrm o}=\Hom(P_{\mathcal B_{\mathrm n}},M)$, so that $M\simeq\mathbf m^{\mathrm o}\widehat\otimes_{E_{\mathcal B_{\mathrm n}}}P_{\mathcal B_{\mathrm n}}$, the equivalence being exact, faithful and compatible with the torus action. Let $J_{\mathrm o}$ be the augmentation ideal of $\cO[[T_{\mathrm o}/Z_{\mathrm o}]]$. The dual of $M/J_{\mathrm o}M$ is the subspace of $W$ fixed by this compact torus, hence is admissible for $G_{\mathrm n}=\prod_{v\in\Sn}\GL_2(\Q_p)$. By the exact block equivalence and \cite[Proposition~A.1.4]{Zha25}, $\mathbf m^{\mathrm o}/J_{\mathrm o}\mathbf m^{\mathrm o}$ is finite over $E_{\mathcal B_{\mathrm n}}$. Topological Nakayama then makes $\mathbf m^{\mathrm o}$ finite over $E_{\mathcal B_{\mathrm n}}\widehat\otimes\cO[[T_{\mathrm o}/Z_{\mathrm o}]]$, hence over
\[
A_0=\Big(\widehat\bigotimes_{v\in\Sn}R^{\ps}_v\Big)\widehat\otimes_\cO\cO[[T_{\mathrm o}/Z_{\mathrm o}]],
\]
since $E_{\mathcal B_{\mathrm n}}$ is finite over its centre. The local centres at $\Sn$ commute with $N_0$, the $U_v$ and their projectors, so local--global compatibility passes to ordinary parts \cite[Lemma~3.5]{Die26}, and the action of $A_0$ factors through $\T$. As $\mathbf m^{\mathrm o}$ is faithful over $\T$, we get $\T\hookrightarrow\mathrm{End}_{A_0}(\mathbf m^{\mathrm o})$, so $\T$ is finite over the noetherian ring $A_0$. Since $\mathbf m^{\mathrm o}$ is $\cO$-torsion free, $\varpi$ is a non-zero-divisor on $\T$, and the minimal primes of $\T$ have characteristic $0$.

\emph{The dimension estimate.} Put $A=A_0/\varpi$ and $R=A\widehat\otimes_\F\Lambda'$. Pan's dimension formula \cite[Proposition~3.6.12]{Pan22}, with the torus variables kept in the central coefficient ring, gives
\[
\dim_R(N\widehat\otimes_{E_{\mathcal B_{\mathrm n}}}P_{\mathcal B_{\mathrm n}})\leq\dim_AN+n
\]
for finitely generated modules $N$ over $(E_{\mathcal B_{\mathrm n}}/\varpi)\widehat\otimes\F[[T_{\mathrm o}/Z_{\mathrm o}]]$, with the same proof \cite[Lemmas~3.6.8--3.6.11]{Pan22}: if $\dim_AN=0$, the torus acts through a finite quotient and $N\widehat\otimes P_{\mathcal B_{\mathrm n}}$ is dual to a smooth representation of finite length of $\prod_{v\in\Sn}\GL_2(\Q_p)$, of Gelfand--Kirillov dimension at most $n$ \cite[Lemma~3.6.14]{Pan22}, and the induction on a central parameter is unchanged. More explicitly, the associated graded ring of $R$ is noetherian, and the commuting $A$- and $\Lambda'$-actions on the tensor product give the Artin--Rees and dimension properties of \cite[Lemmas~3.6.9--3.6.11]{Pan22}. For a parameter $a\in A$, first remove its bounded torsion; the exact block equivalence preserves the resulting injection by $a$, and passage to the quotient by $a$ lowers the dimension by one. Induction on $\dim_AN$ gives the displayed inequality, with the torus contribution in the base dimension and the fibre bound $n$. Whenever the tensor product is finitely generated over $\Lambda'$, its $R$-dimension equals its $\Lambda'$-dimension by \cite[Lemma~3.6.8]{Pan22}. This finiteness holds for the submodule of $M/\varpi$ used below; it is not needed for arbitrary $N$. Let $\mathfrak p$ be a minimal prime of $\T$. Then $\mathbf m^{\mathrm o}[\mathfrak p]\neq0$, and it is $\varpi$-saturated by torsion-freeness, so $N=\mathbf m^{\mathrm o}[\mathfrak p]/\varpi\hookrightarrow\mathbf m^{\mathrm o}/\varpi$ is non-zero. Its image $N\widehat\otimes P_{\mathcal B_{\mathrm n}}$ is a non-zero submodule of $M/\varpi\simeq\Lambda'^{\oplus r}$; as $\Lambda'$ is a domain of dimension $3n+o$, it has dimension $3n+o$, and so $\dim_AN\geq2n+o$. Since $A$ acts on $N$ through $\T/(\mathfrak p,\varpi)$,
\[
\dim\T/\mathfrak p=1+\dim\T/(\mathfrak p,\varpi)\geq1+2n+o=1+2d-o.
\]

\emph{Occurrence.} Let $\mathfrak P$ be a closed point of $\T[1/p]$ and $\mathfrak q$ its contraction to $\T$. As $\mathbf m^{\mathrm o}$ is finite and faithful, $\mathbf m^{\mathrm o}\otimes_\T k(\mathfrak P)\neq0$, and $\mathbf m^{\mathrm o}/\mathfrak q\mathbf m^{\mathrm o}$ is finite over $\cO$. After enlarging $\cO$, its quotient by its (bounded) $\cO$-torsion has a non-zero torsion-free quotient $Q$ on which $\T$ acts through $\mathfrak P$. By the block equivalence, $Q\widehat\otimes P_{\mathcal B_{\mathrm n}}$ is a non-zero compact torsion-free quotient of $M/\mathfrak qM$, and its continuous dual gives $(S^{\mathrm o}_{\xi'}\otimes E)[\mathfrak P]\neq0$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

We keep the setting of Section~\ref{sec:setup} and the component $C$ of Proposition~\ref{prop:GW}.

By Lemma~\ref{lem:dense} there is a good point $y\in D$. We denote also by $y$ its image in $\Spec R^{\mathrm o}$, which lies in $C$ (in the generic case $D\subset C$). By Proposition~\ref{prop:hida}(3), $y$ is the image of a prime of $\T^{\mathrm o}_{\xi',\mathfrak m'}$ for some $\xi'\in\Xi$. Let $W$ be an irreducible component of $\Spec\T^{\mathrm o}_{\xi',\mathfrak m'}$ containing it, viewed as a closed subset of $\Spec R^{\mathrm o}$ through the surjection $R^{\mathrm o}\twoheadrightarrow\T^{\mathrm o}_{\xi',\mathfrak m'}$. Then $W=V(\mathfrak p_W)$, where $\mathfrak p_W$ is the inverse image in $R^{\mathrm o}$ of a minimal prime of $\T^{\mathrm o}_{\xi',\mathfrak m'}$; it is an irreducible closed subset of $\Spec R^{\mathrm o}$ containing $y$, though a priori not an irreducible component of it. Let $\mathfrak q'\subset\mathfrak p_W$ be a minimal prime of $R^{\mathrm o}$. Since $y\in W$, we have $\mathfrak q'\subset\mathfrak p_W\subset\mathfrak p_y$. By Proposition~\ref{prop:smooth}, $\mathfrak q$ is the unique minimal prime of $R^{\mathrm o}$ contained in $\mathfrak p_y$, so $\mathfrak q'=\mathfrak q$ and $W\subset C$. By Propositions~\ref{prop:dimT} and~\ref{prop:smooth},
\[
\dim W\geq1+2d-|\So|=\dim C,
\]
so $W=C$. In particular $x\in W$: there is a maximal ideal $\mathfrak P$ of $\T^{\mathrm o}_{\xi',\mathfrak m'}[1/p]$ above $x$, with $\psi_{v,1}(\mathfrak P)=\psi_v(x)=\psi^{\cl}_v$ for $v\in\So$. Let $\mathfrak p$ be the corresponding maximal ideal of the big Hecke algebra and $\mu=\bigotimes_{v\in\So}\mu_v$ the character of the torus at $\So$ given by $\mathfrak P$, so that $\mu_{v,1}\circ\Art^{-1}=\psi^{\cl}_v$. By Proposition~\ref{prop:dimT}, $(S^{\mathrm o}_{\xi'}\otimes E)[\mathfrak P]\neq0$, and since $\Ord_P$ is left exact this says that $\Ord_P((S_{\xi'}\otimes E)[\mathfrak p])[T_{\mathrm o}=\mu]\neq0$. Then $\rho(\mathfrak p)\simeq\rho$ is irreducible, and the hypotheses of \cite[Theorem~4.2]{Die26}, including this occurrence of $\mu$, hold by (N) and (O). Hence $\rho$ is modular over the field of §\ref{subsec:field}, and over the original field by solvable descent. This proves Theorem~\ref{thm:main}. \qed

\section{Remarks}

\begin{remark}\label{rem:b}
The essential use of condition (a) is Lemma~\ref{lem:red}(1) in the generic case, and through it the equality $\dim D=1+d$. In the trivial case (a) holds automatically, and its role is played by Lemma~\ref{lem:red}(2), that is, by the smoothness of $R^{\ps}_v$ for the residual pseudo-representation $1+1$ \cite[Corollary~9.13]{Pas13}, which makes the graph of $\psi\mapsto\psi+\chi\psi^{-1}$ cut out by three equations in a ring with two additional variables. In Proposition~\ref{prop:GW}, (a) also gives the vanishing of $H^0(G_{F,\Sigma},\ad^0\rhobar_b(1))$ and the smoothness of the local rings, but there one could argue as in \cite[Lemma~5.4.1]{Zha25} with weaker information. If $\bar\chi|_{G_{\Q_p}}=\omega^{\pm1}$ and $p>3$, the reducible locus at a place of $\Sn$ is cut out by two equations: $R^{\ps}_v\simeq\cO[[x_0,x_1,y_0,y_1]]/(x_0y_1-x_1y_0)$ and the reducible quotient is $R^{\ps}_v/(x_0,x_1)$ \cite[Lemma~7.4.4]{Pan22}. Then $D$ only has dimension at least $1+|\So|$. It lies in the fully ordinary locus, of dimension at most $1+d$, but its map to $\Spec\Lambda$ need not be dominant, so the density argument for de Rham points of Section~\ref{sec:classical} does not apply.
\end{remark}

\begin{remark}\label{rem:bcheck}
Since $\rhobar^{ss}|_{G_v}\simeq\bar\chi_1|_{G_v}\oplus\bar\chi_2|_{G_v}$ for every $v\mid p$, condition (a) can be checked at a single place above $p$, of $\Sn$ or of $\So$, from the local behaviour of $\rho$ there. It suffices that the ratio of the two residual characters restricted to the inertia group $I_v$ is not $\omega^{\pm1}$. Condition (a) excludes some natural cases. If $\rho_v$ is crystalline with consecutive Hodge--Tate weights, the ratio is $\omega^{\pm1}$ on inertia, and (a) can only hold through the unramified parts of the two characters. If $\rho_v$ is of Steinberg type with consecutive Hodge--Tate weights, then $\rhobar_v^{ss}$ is a twist of $1\oplus\omega$, and (a) fails. On the other hand, there are cases in which (a) can be verified directly.
\begin{itemize}
\item \emph{Fontaine--Laffaille case.} Assume that $\rho_v$ is crystalline with Hodge--Tate weights $\{0,k-1\}$, twisted by a character, with $2\leq k\leq p-1$. By Fontaine--Laffaille theory \cite{FL82}, if $\rhobar_v$ is reducible, then the characters of $\rhobar^{ss}_v|_{I_v}$ are, up to a common twist, $1$ and $\omega^{1-k}$, in our convention $\HT(\varepsilon)=-1$. Hence (a) holds as soon as $k-1\not\equiv\pm1\pmod{p-1}$, that is, for $3\leq k\leq p-2$.
\item \emph{Principal series types.} Assume that $\rho_v$ is potentially crystalline of tame principal series type, with Hodge--Tate weights $\{0,k-1\}$ up to twist, becoming crystalline over a tamely ramified extension of ramification index $e$ with $e(k-1)<p-1$. Caruso's description of torsion semistable representations in the range $er<p-1$ \cite{Car06} can then be combined with the descent data of the given type to determine the two residual inertial characters. The bound alone does not exclude consecutive exponents: one must check, for the particular type, that their ratio is not $\omega^{\pm1}$. A check of this kind was used in \cite[§4]{Die12b} to verify the corresponding hypothesis in Kisin's modularity lifting theorem \cite{Kis09a}, which at that time was only available under this condition.
\end{itemize}
\end{remark}

\begin{remark}
The argument identifies $C$ with a component of $\Spec\T^{\mathrm o}$ by means of a single regular point. This is the strategy of Böckle \cite{Boc01} and, in a related form, of Khare--Wintenberger: a lower bound for the dimension of the Hecke algebra, together with the regularity of the deformation ring at one modular point, replaces an $R=\T$ theorem. In the residually reducible case it was used by Deo \cite{Deo23} over $\Q$, with Pan's ordinary finiteness \cite[Theorem~5.1.2]{Pan22} providing the modular points, and by Zhang \cite{Zha26}, with Newton--Thorne \cite{NT23} providing the regularity; steps (2)--(4) follow the same pattern. Here the lower bound comes from Pan's Gelfand--Kirillov dimension argument, adapted to the partially ordinary Hecke algebra in Proposition~\ref{prop:dimT}, and the regular point comes from the fully ordinary subfamily $D$. At these points the ordinary character carried by the Hecke algebra is the classical one even when the local representation is split (Proposition~\ref{prop:hida}). This is why no non-split points are needed, in contrast with the density argument based on \cite[Theorem~A]{Die26}.
\end{remark}

\begin{remark}
In \cite[Theorem~A]{Die26}, the non-split hypothesis is used to pass from pro-modularity for the big Hecke algebra to o-pro-modularity at $x$, by Emerton's adjunction \cite[Proposition~4.1]{Die26}. Here o-pro-modularity is obtained directly for the whole component $C$, and no pro-modularity theorem for the big Hecke algebra is used.
\end{remark}

\begin{remark}\label{rem:Pan}
When $\So=\emptyset$, that is, when $\rho_v$ is irreducible for every $v\mid p$, the argument above is essentially that of Zhang \cite[Theorem~5.5.1]{Zha26}. Under the condition $\bar\chi|_{G_{F_v}}\neq\omega^{\pm1}$ for $v\mid p$, he identifies the union of the irreducible components of the pseudo-deformation ring of dimension at least $1+2d$ with the reduced big Hecke algebra of completed cohomology. Combined with the classicality criterion (\cite[Theorem~4.2]{Die26} with no ordinary places, which rests on \cite{CDP14}), this recovers Pan's theorem \cite[Theorem~7.1.1]{Pan22} under condition (a), with the $R=\T$ theorem at nice primes \cite[§4]{Pan22} replaced by the theorem of Newton--Thorne. In that case $R^{\mathrm o}$ is the pseudo-deformation ring with the tame conditions, $\T^{\mathrm o}$ is the big Hecke algebra, Proposition~\ref{prop:dimT} is \cite[Theorem~3.6.1]{Pan22}, Proposition~\ref{prop:GW} is replaced by \cite[Lemma~7.1.3]{Pan22}, and the cut of Section~\ref{sec:classical} is \cite[Lemma~7.2.1 and Corollary~7.2.3]{Pan22}. Condition (a) is essential here as well: the two cases of Theorem~\ref{thm:main} are Pan's cases~1 and~2 \cite[§§7.2--7.3]{Pan22}, and the method does not reach the case $\bar\chi|_{G_{\Q_p}}=\omega^{\pm1}$ of \cite[§7.4]{Pan22} (Remark~\ref{rem:b}). The contribution of the present paper is the partially ordinary setting $\So\neq\emptyset$.
\end{remark}

\begin{remark}\label{rem:trivial}
In the trivial case, the character cover is the one introduced by Pan in the proof of his theorem when $\bar\chi|_{G_{F_v}}=1$ \cite[§7.3]{Pan22}, and it is also used by Zhang \cite[§4.2]{Zha26}. In both places it serves to produce pro-modular points on a fully ordinary family of dimension $1+d$. Here the family is constructed inside the partially ordinary setting, with the ordinary characters at the places of $\So$ kept fixed, and it serves to produce a regular modular point. Two new features appear. First, the point $x$ and the points of $C$ carry the ordinary characters at the places of $\So$ as data, since they are not determined by the pseudo-representation; this is why $R^{\mathrm o}$ is defined as a moduli space of tuples, and why the comparison of Proposition~\ref{prop:GW} is made after localization at the point of the lattice, where the two local characters are distinct. Secondly, when $\bar\chi$ is quadratic, the field $K=F(\bar\chi)$ is a CM field in which every place above $p$ splits, and the family $D$ may be a CM family; the vanishing theorem of Newton and Thorne still applies at its good points, since $K\not\subset F(\mu_{p^\infty})$ (Proposition~\ref{prop:hida}(1)).
\end{remark}

\begin{remark}\label{rem:TIapp}
In the trivial case, condition (a) holds automatically, so Theorem~\ref{thm:main} contains the extension of \cite[Theorem~A]{Die26} to the case $\bar\chi|_{G_{F_v}}=1$, without the hypothesis that $\rho_v$ is non-split for $v\in\So$. The same holds for the applications of \cite[Theorem~A]{Die26} given in \cite[§§5--6]{Die26}, whose condition (R) includes $\bar\chi|_{G_{F_v}}\neq1$. For instance, let $A/F$ be an abelian variety of $\GL_2$-type and $\lambda$ a prime of its coefficient field above $p$, and assume that $\rhobar_{A,\lambda}^{ss}=\bar\chi_1\oplus\bar\chi_2$ with $\bar\chi=\bar\chi_1\bar\chi_2^{-1}$ extending to $G_\Q$ and $\bar\chi|_{G_{F_v}}=1$ for $v\mid p$. Then $\rho_{A,\lambda}$ is absolutely irreducible and odd \cite[Lemmas~6.1 and~6.2]{Die26}, and de Rham with Hodge--Tate weights $\{-1,0\}$ (for the Tate module in our convention) at every $v\mid p$. Taking for $\So$ the set of places at which it is reducible, Theorem~\ref{thm:main} (or \cite{Pan22} if $\So$ or $\Sn$ is empty) shows that $\rho_{A,\lambda}$ is modular. In contrast with the proof of \cite[Theorem~B]{Die26}, no local indecomposability theorem \cite{Zhao14} is needed, nor a separate treatment of the CM case. Similarly, \cite[Corollary~5.3]{Die26}, on representations of discrete series type at every place above $p$, and \cite[Theorem~B$'$]{Die26}, which is deduced from \cite[Theorem~B]{Die26}, hold when $\bar\chi|_{G_{F_v}}=1$, with Theorem~\ref{thm:main} in place of \cite[Theorem~A]{Die26}.
\end{remark}

\end{document}